\ifdefined\XeTeXversion
  \PassOptionsToPackage{xetex}{hyperref}
\else
  \ifdefined\pdfoutput\pdfoutput=1\fi
  \ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
  \ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
  \ifdefined\pdftrailerid\pdftrailerid{}\fi
\fi
\documentclass[a4paper,twocolumn,unpublished,nopdfoutputerror]{quantumarticle}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=quantumviolet,citecolor=quantumviolet,urlcolor=quantumviolet}
\definecolor{deepteal}{HTML}{00736D}
\definecolor{ochre}{HTML}{A94819}
\definecolor{ink}{HTML}{202632}
\definecolor{guide}{HTML}{B2B4BF}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathcal Q}
\newcommand{\G}{\mathcal G}
\newcommand{\E}{\mathcal E}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\la}{\Lambda}
\newcommand{\un}{\mathbf{1}}
\newcommand{\sy}{\mathsf{s}}

\newcommand{\lean}[1]{\texttt{\footnotesize #1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\begin{document}
\title{Exact fault distances and adaptive recovery\newline for native CCZ gates on cubic codes}
\author{Bowei Liu}
\affiliation{Department of Physics, Princeton University, Princeton, New Jersey 08544, USA}
\date{}
\maketitle
\hypersetup{pdftitle={Exact fault distances and adaptive recovery for native CCZ gates on cubic codes},pdfauthor={Bowei Liu}}

\begin{abstract}
A perfect stabilizer measurement can erase information needed for error correction. We determine exactly when this happens for the two-layer controlled-controlled-$Z$ circuit on three copies of a cubic toric code with arbitrary translation periods. Each fault may act on all three outputs of one gate. The shortest $\ell_1$ period $d$ gives the detection distance. Correction of $r$ faults is possible exactly when $2r<d$. We attain this radius by inserting Clifford feedback between plaquette and star measurements, even when the physical flip is ambiguous. If all plaquettes are read out first, adding star readout on one block preserves the radius. Adding it on two or three blocks before any correction replaces $d$ by a second lattice distance $b$, with $2d/3\le b\le d$. We construct codes with $b=d$ at every odd distance. Under full readout the minimum block lengths for one through four faults are $21$, $96$, $258$ and $534$ qubits. We formalize the proofs in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

Consider three 27-qubit blocks. Each encodes three qubits. A circuit of 54 physical CCZ gates implements two independent logical CCZ gates on six of the nine logical qubits. Suppose one physical gate fails, with its location unknown. A recovery exists for every such fault. Now insert a perfect measurement of a product of two stabilizers, one on each of two blocks. Even with its one-bit outcome \emph{and} all the data qubits, recovery can become impossible.

The example uses a tilted cubic torus. Reflecting just one coordinate in the prescription for the gates restores single-fault correction after measuring \emph{all} stabilizers. Both orientations have the same underlying code and the same number of gates. The difference comes from which partners an early error encounters in the second layer. We also give a recovery that works in \emph{either} orientation. It measures the plaquettes first, uses their outcomes to select a Clifford operation and only then measures the stars.

This paper gives an exact criterion for every torus of this kind. Let $\la\subset\Z^3$ be a full-rank period lattice and put $N=[\Z^3:\la]$. There are $n=3N$ data qubits per block. Define
\begin{align}
 \rho(x,y,z)&=\max\big\{|x+y+z|,\, |x|+|y|,\notag\\[-2pt]
             &\hspace{3.5em}|y|+|z|,\,|z|+|x|\big\}, \label{eq:rho}\\
 d&=\min_{0\ne p\in\la}\|p\|_1,\qquad
 b=\min_{0\ne p\in\la}\rho(p). \label{eq:db}
\end{align}
The norm $\rho$ assigns cost two to the six signed body diagonals with mixed signs. An ordinary edge costs one. This saving of one step has an operational origin. Two fault histories can share an early gate. In the presence of a measured check their interference can act along three edges, although the shared gate costs just one fault in each history.

\begin{theorem}[Native faults and readout]\label{thm:main}
Use the ordered matchings in Sec.~\ref{sec:circuit}, with ideal input, measurement and recovery. At each of at most $r$ locations allow an arbitrary complex operator on the three outputs. Allow coherent linear combinations over all choices of locations and operators.
\begin{enumerate}
\item Projection onto the code gives the ideal gate up to a scalar for every allowed error exactly when $r<d$.
\item A common recovery exists exactly when $2r<d$. Plaquette readout, Clifford feedback, star readout and a final Pauli correction suffice.
\item First measure all $Z$ plaquettes and the $X$ stars on the blocks in $R\subseteq\{A,B,C\}$. A recovery conditioned on this record exists exactly when
\begin{equation}
 2r<\begin{cases}
 d,& |R|\le 1,\\
 b,& |R|\ge 2 .
 \end{cases} \label{eq:block}
\end{equation}
\end{enumerate}
For full readout in the correctable range a Pauli frame suffices. The distances satisfy $2d/3\le b\le d$. If $b\le 2r$, a single binary measurement of a product of at most $b$ stars on $B,C$ already admits an uncorrectable pair of local Pauli fault patterns.
\end{theorem}

The theorem concerns the complete nine-logical-qubit space. The criteria before readout and after full readout also hold on the smaller input spaces for one or two independent CCZ gates. We give the embeddings in Sec.~\ref{sec:circuit}. The distinction between $d$ and $b$ matters for finite codes through the radii $\lfloor(d-1)/2\rfloor$ and $\lfloor(b-1)/2\rfloor$. Distinct distances can give equal integer radii.

\paragraph{Relation to earlier work.}
The ideal gates use an established construction. Breuckmann \emph{et al.} describe the six paths of the cubical cup product \cite[Sec.~6.4.3]{cups}. Jacob, McLauchlan and Browne give the two-layer circuit for weight-two trivariate tricycle codes and report the six logical CCZ terms in their examples \cite[Fig.~8 and Eq.~(52)]{jacob}. Menon \emph{et al.} develop tricycle codes and protocols for preparing CCZ states with circuit-level noise \cite{magic}. Zou checks the determinant phase on ten period lattices \cite[discussion before the acknowledgements]{zou}. Appendix~\ref{app:logical} gives a direct proof for every finite quotient, including quotients with coincident vertex or edge incidences.

The propagation of non-Pauli errors through a three-dimensional CCZ construction was analyzed by Scruby, Vasmer and Browne \cite{scruby}. Our local geometric argument is related to the use of fillings that exclude nontrivial cycles in Condition~C of Ref.~\cite[Def.~5]{condition}. We bound the required region for \emph{pairs} of arbitrary faulty circuits. To analyze a measurement we use the Knill--Laflamme criterion \cite{kl} separately on each outcome \cite[Thm.~16]{branchkl}. We calculate the exact cost of the additional edges that these tests can expose and construct physical faults attaining that cost.

\paragraph{Scope.}
We count a physical CCZ and its three outputs as one native location. Only these locations can fail. A measurement here is an ideal projective instrument that outputs a classical record and retains the projected quantum state. For the existence statements we allow a joint recovery of unbounded complexity. The explicit decoder in Sec.~\ref{sec:feedback} has polynomial classical cost at fixed $r$. These assumptions isolate the information cost of readout. Noise in extraction, routing and ancillary preparation would require a different analysis.

\section{The circuit and its logical action}\label{sec:circuit}
Write $q:\Z^3\twoheadrightarrow V$ for the quotient map with kernel $\la$. We also use $q$ for a surjection onto any isomorphic finite abelian group. Let $e_i$, $i\in\Z/3$, be the positive unit steps and abbreviate $v+q(e_i)$ by $v+i$ when $v\in V$. The three blocks are labelled $A,B,C$ in this order, also denoted by $0,1,2$.

\subsection{Cubic code}
Each block has one qubit for every directed positive edge $(v,i)$ with tail $v$ and head $v+i$. The edge keeps its direction label even when the quotient identifies endpoints. A binary edge field $x$ is \emph{flat} if, for every $v,i,j$,
\begin{equation}
 x(v,i)+x(v+i,j)=x(v,j)+x(v+j,i).
 \label{eq:flat}
\end{equation}
All field arithmetic is in $\F$. A vertex function $f$ has gradient $(\partial f)(v,i)=f(v)+f(v+i)$. Each plaquette $Z$ check tests \eqref{eq:flat}, and the star $X$ at $v$ translates $x$ by the gradient of the indicator of $v$. Multiplicities are counted modulo two.

A basis word $x=(x_A,x_B,x_C)$ consists of three fields. Let $\G=(\F^V)^3$ be the space of vertex labels, and write $T_h\ket{x}=\ket{x+h}$. The joint CSS code $\Q$ consists of amplitudes supported on flat words and invariant under every $T_{\partial f}$, $f\in\G$. In particular, its projector is
\begin{equation}
 (P\psi)(x)=\frac{\un_{\mathrm{flat}}(x)}{|\G|}
     \sum_{f\in\G}\psi(x+\partial f).
 \label{eq:P}
\end{equation}
The redundant constants in $\G$ do not change the average.

\subsection{Two matchings}\label{sec:match}
At each $(v,i)$ a gate acts on the three physical legs
\begin{equation}
 \begin{array}{@{}ccc@{}}
 A & B & C\\ \midrule
 (v,i) & (v-j,j) & (v-j-k,k)
 \end{array}. \label{eq:legs}
\end{equation}
Here $(j,k)=(i+2,i+1)$ in the first layer and $(j,k)=(i+1,i+2)$ in the second, with axis indices taken modulo three. In both layers apply a CCZ to these three qubits for every choice of $(v,i)$. Each leg map is a permutation of the edge labels. Thus a layer consists of $n$ disjoint gates, and there are $2n$ native locations. The three legs form a path in order $C,B,A$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>={Stealth[length=4.6pt,width=4.1pt]},
 edge/.style={line width=.52pt,guide},
 first/.style={line width=1.35pt,deepteal,->,shorten >=1pt},
 second/.style={line width=1.35pt,ochre,->,shorten >=1pt},
 mid/.style={line width=1.45pt,quantumviolet,->,shorten >=1pt},
 lab/.style={font=\footnotesize,inner sep=1.3pt}]
\foreach \u in {0,4.1}{
 \begin{scope}[xshift=\u cm]
 \coordinate (o) at (0,0);
 \coordinate (x) at (1.68,0);
 \coordinate (y) at (.83,.70);
 \coordinate (z) at (0,1.44);
 \coordinate (xy) at (2.51,.70);
 \coordinate (xz) at (1.68,1.44);
 \coordinate (yz) at (.83,2.14);
 \coordinate (xyz) at (2.51,2.14);
 \draw[edge] (o)--(x)--(xz)--(z)--cycle
   (z)--(yz)--(xyz)--(xz) (x)--(xy)--(xyz);
 \draw[edge,densely dashed] (o)--(y)--(xy) (y)--(yz);
 \ifdim\u pt=0pt
   \draw[first] (o)--(x) node[midway,below,lab] {$C$};
   \draw[first] (x)--(xy) node[midway,below right,lab] {$B$};
   \draw[second] (o)--(y) node[midway,above left,lab] {$C$};
   \draw[second] (y)--(xy) node[midway,above,lab] {$B$};
   \draw[mid] (xy)--(xyz) node[midway,right,lab] {$A$};
   \node[lab] at (1.25,2.52) {\textsf{(a) Physical triples}};
 \else
   \draw[second] (z)--(yz) node[midway,above left,lab] {$+e_1$};
   \draw[mid] (yz)--(y) node[pos=.77,left,lab,fill=white,inner sep=.4pt] {$-e_2$};
   \draw[first] (y)--(xy) node[midway,below,lab] {$+e_0$};
   \draw[ink,densely dashed,->] (z)--(xy);
   \node[lab,fill=white] at (1.57,1.18) {$\delta_2$};
   \node[lab] at (1.25,2.52) {\textsf{(b) One target block}};
 \fi
 \end{scope}
}
\end{tikzpicture}
\caption{Two uses of a cube. (a) For $i=2$, the first path (green) and the second (orange) share the last leg (purple). The six choices of the ordered axes give six paths per cube. (b) For a shared early fault, the two later partners and the direct edge in a \emph{single} block trace a path with net displacement $(1,1,-1)$. The middle edge is traversed backwards. The dashed diagonal has readout cost two.}
\label{fig:path}
\end{figure}

Let $P_0,P_1$ be the binary sums of the local monomials $\mu(z)=z_Az_Bz_C$ in the respective layers. The ideal circuit is
\begin{equation}
 U\ket{x}=(-1)^{P_0(x)+P_1(x)}\ket{x}.
\end{equation}
A flat field has three binary periods, obtained by integrating it on lifts of a basis of $\la$. Arrange the three row vectors of periods in a matrix $L$ with rows $A,B,C$ and columns $0,1,2$. Write $\ket{L}_{\rm enc}$ for the normalized uniform orbit at these periods.

\begin{prop}[Logical circuit]\label{prop:logical}
The $512$ orbit states form an orthonormal basis of $\Q$. In any common period basis the circuit acts by
\begin{equation}
 U\ket{L}_{\rm enc}=(-1)^{\det_{\F} L}\ket{L}_{\rm enc}.
 \label{eq:det}
\end{equation}
\end{prop}

A proof by integer carries in a fundamental box is given in Appendix~\ref{app:logical}. A change of period basis has determinant one over $\F$.

\paragraph{One or two CCZ gates.}
To use the circuit, place the two data triples $p,m\in\F^3$ at the indicated slots and initialize the diagonal entries to logical zero. This gives
\begin{align}
 L&=\begin{pmatrix}
 0&p_A&m_A\\ m_B&0&p_B\\ p_C&m_C&0
 \end{pmatrix},\notag\\
 \det L&=p_Ap_Bp_C+m_Am_Bm_C .
 \label{eq:slots}
\end{align}
The two triples undergo independent CCZ gates. Setting $m=0$ gives a single gate. The prescription holds on arbitrary superpositions. For example, preparing the six active slots in $\ket{+}$ produces two encoded CCZ resource states before any transfer to another code. Menon \emph{et al.} also isolate these two triples by measuring the diagonal slots of a determinant state and correcting the resulting logical phases \cite[Fig.~6]{menon}. Initialization at zero fixes the corresponding branch in advance.

\section{Fault histories and recovery}\label{sec:fault}
\subsection{Local faults give an exact operator span}
At a bad location $g$ put an arbitrary $8\times 8$ complex matrix immediately after the ideal CCZ. This includes an arbitrary replacement of that gate since CCZ is unitary. The model permits correlated errors on the three legs. There are no other faulty operations.

Write a faulty circuit as $EU$. We study the error $E$ on the ideal output, since $U$ maps $\Q$ onto itself. Let $\E_r$ be the complex span of all such $E$ with at most $r$ bad gates. For a set $F$ of faulty locations, call the three legs of each member of $F$ the \emph{direct} qubits of $F$. A history fixes the set $F$, a first-layer flip $a_F$, a second-layer flip $c_F$, and a complex function $w_F$. The flips are supported on the direct qubits in their respective layers. The function depends only on the initial bits of the direct qubits. We also use $F$ for the history when taking its size or its union with other locations.

Put $e_F=a_F+c_F$ and
\begin{equation}
 R_a(x)=P_1(x+a)+P_1(x).
\end{equation}
The history operator has the form
\begin{equation}
 E_F\ket{x}=w_F(x)(-1)^{R_{a_F}(x)}\ket{x+e_F}.
 \label{eq:history}
\end{equation}
The quadratic phase $R_a$ is the effect of propagating a flip through the second matching.

\begin{lemma}[History expansion]\label{lem:span}
The operators \eqref{eq:history} with $|F|\le r$ span exactly $\E_r$.
\end{lemma}
\begin{proof}
Expand both layers in computational basis matrix elements. A term with flips $a,c$ has intervening word $x+a$ and final word $x+a+c$. The product of the local matrix elements depends only on the direct bits of $x$, since $a$ is fixed. Dividing out the ideal phase leaves $(-1)^{R_a(x)}$. Each clean leg enforces zero flip at its layer.

Conversely, expand $w_F$ in indicators of assignments to the direct bits. For one assignment use at each bad gate a matrix unit whose column is the assigned local input and whose row adds the prescribed flip. At a late gate include the fixed early flip in the column. The matchings ensure that all direct bits are tested and that exactly the prescribed intermediate word survives. Multiplying by the indicator coefficient and summing realizes the history in the span.
\end{proof}

\subsection{What correction means}
For a family $(E_i)$ we require one unitary $W$ with an initialized ancilla $\eta$ such that
\begin{equation}
 W(\eta\otimes E_i\psi)=\eta_i\otimes\psi
       \quad(\psi\in\Q).
 \label{eq:unitary}
\end{equation}
The tag $\eta_i$ may depend on the error and must be independent of the logical input. This condition handles superpositions and entanglement with a reference by linearity. The recovery problem after measurement uses $E_i$ replaced by $B_\sigma E_i$ and allows a separate $W_\sigma$ for each classical record $\sigma$. We keep the branch amplitudes unnormalized.

For completeness, the necessary and sufficient inner product condition is
\begin{equation}
 P E_i^\dagger E_j P=\gamma_{ij}P .
 \label{eq:KL}
\end{equation}
Necessity follows by taking inner products in \eqref{eq:unitary}. For sufficiency take a fixed unit $\eta\in\Q$ on a copy of the physical register and use tags $E_i\eta$. Equation~\eqref{eq:KL} makes the two indexed families in \eqref{eq:unitary} have equal Gram matrices. The induced linear map on their spans is a well-defined isometry. Complete orthonormal bases of the two complements to extend it to $W$. This is the unitary form of exact error correction \cite{kl}. The same proof applies to each outcome, including zero branches \cite{branchkl}.

\subsection{Which pairings does a measurement test?}\label{sec:fourier}
Let $\sy(x)$ be the entire plaquette syndrome and $M_s$ the diagonal projector onto $\sy(x)=s$. For $\alpha,f\in\G$ write $\chi_\alpha(f)=(-1)^{\alpha\cdot f}$. The joint projectors are
\begin{equation}
 B_{s,\alpha}= M_s \frac{1}{|\G|}
      \sum_{f\in\G} \chi_\alpha(f)\,T_{\partial f}.
 \label{eq:branch}
\end{equation}
Plaquette labels are invariant under gradients. Character orthogonality then gives mutually orthogonal projectors summing to the identity. Impossible records give zero projectors. The zero record gives $P$.

When a linear function of the star outcomes is measured, the Lüders projector for one outcome is the \emph{sum of projectors} over its fiber, applied before taking the inner product. Measuring everything and subsequently deleting part of the classical record can remove additional coherence.

By Fourier inversion, the branch conditions \eqref{eq:KL} for full readout are equivalent to
\begin{equation}
  P E_F^\dagger T_h D E_G P\in\C P ,
  \qquad h=\partial f ,
 \label{eq:moment}
\end{equation}
for all histories of size at most $r$ and every diagonal $D$ that is a function of $\sy$. Indeed, \eqref{eq:branch} expands each projector in these tests. Conversely, with $D(x)=w(\sy(x))$, one has
\begin{equation}
 T_{\partial f}D=\sum_{s,\alpha}w(s)\,\chi_\alpha(f)B_{s,\alpha}.
\end{equation}
For readout on blocks $R$, take $f$ supported on $R$. For general linear readout, take $f$ in the image of its transpose. For plaquettes alone take $h=0$. With no prior measurement use only $h=0$ and $D=I$. Sesquilinearity and Lemma~\ref{lem:span} extend each test to the entire error space.

\subsection{Reducing a pairing to its relevant edges}
Put $\Delta=e_F+e_G$. The operator between the two code projectors in \eqref{eq:moment} takes $\ket{x}$ to $K(x)\ket{x+\Delta+h}$, where
\begin{align}
 K(x)&=\overline{w_F(x+\Delta+h)}\,w_G(x)\notag\\[-2pt]
 &\quad{}\times D(x+e_G)(-1)^{\Phi(x)}, \label{eq:K}\\
 \Phi(x)&=R_{a_F}(x+\Delta+h)+R_{a_G}(x).
 \label{eq:cross}
\end{align}
If $\Delta$ is nonflat, the pairing vanishes, since $h$ is a gradient. Suppose $\Delta$ is a gradient. Projection as in \eqref{eq:P} then averages $K$ over a gradient orbit. To obtain a scalar it suffices that this average be the same on every flat orbit.

Call an edge set \emph{cleanable} if the restriction of every flat field to it agrees with a gradient. Suppose that, except for $D$, the weight $K$ depends only on a cleanable set in each block. For any flat word $x$ choose a gradient $g$ that agrees there. For every $y$,
\begin{equation}
 K(x+y)=K(g+y),
 \label{eq:translate}
\end{equation}
since adding either flat word also preserves the plaquette syndrome in $D$. Averaging over gradient words $y$ proves the assertion. We next bound the sets needed in \eqref{eq:translate}.

\section{A geometric bound for the exposed edges}\label{sec:geometry}
We use two facts about the grid. First, the pullback of a flat field to $\Z^3$ is a gradient. Indeed, integrate the field from the origin along unit steps. Adjacent steps in distinct directions can be exchanged by \eqref{eq:flat}, including after reversing a direction. Backtracking cancels, so the integral is path independent. Second, a lifted region of diameter smaller than the shortest period contains no two different lifts of the same vertex. The following version permits disconnected regions.

\begin{lemma}[Cleaning by diameter]\label{lem:clean}
Use either $\ell_1$ or $\rho$, and let $\lambda$ be the corresponding shortest nonzero period length. A patch is a set of grid vertices. It covers $(v,i)$ if it contains both $z$ and $z+e_i$ for some $q(z)=v$. If a finite collection of patches covers a set of edges and the sum of its diameters is less than $\lambda$, that edge set is cleanable.
\end{lemma}
\begin{proof}
Join patches when their projected vertex sets meet. In each connected component align the patches along a spanning tree by period translations, making one common lift agree at each tree edge. By the triangle inequality the aligned union has diameter at most the sum of the component diameters. All other repeated projected vertices therefore agree as well. A potential for the lifted flat field restricts to a well-defined vertex function on the projected component. Components have disjoint vertex sets, so these functions extend to a common potential on $V$.
\end{proof}

In particular $d$ is the $Z$ distance of a block. A $Z$ support of weight below $d$ can be covered by individual unit edges. If it commutes with the stars, its parity vanishes on gradients and hence on all flat fields by Lemma~\ref{lem:clean}. A shortest winding gives a logical operator of weight at most $d$, as proved in Sec.~\ref{sec:upper}.

\subsection{From a flip to a face}
For a source edge $(v,i)$ lift its tail to $z$. Associate to it the square with corner set
\begin{equation}
 Q(z,i)=\{z+\epsilon:\epsilon\in\{0,1\}^3,\ \epsilon_i=1\}.
 \label{eq:face}
\end{equation}
These squares are the usual dual faces shifted by a common half-diagonal. For a source block $s$ and a distinct target block $t$, translate all of them by
\begin{equation}
 \tau_{st}=\begin{cases}
 -(1,1,1),&s<t,\\
 0,&s>t .
 \end{cases}
\end{equation}
For either layer, the target partner of a source edge lies on the perimeter of its translated square. For example, for $s=A,t=B$ the two endpoints relative to the source tail are $-e_j$ and $0$. Adding $(1,1,1)$ puts both in $Q(0,i)$. More generally the three tail offsets in \eqref{eq:legs} are $0,-e_j,-e_j-e_k$. Subtracting the source offset and $\tau_{st}$ from the target endpoints puts both in the corresponding corner set. This verifies all six ordered pairs.

For a field $X$ on $s$ let $H_{st}(X)$ be the union of the projected perimeters for all nonzero edges of $X$.

\begin{lemma}[Small flat surfaces]\label{lem:face}
If $X$ is flat with weight $w<d$, then $X$ is a gradient. For each $t\ne s$, $H_{st}(X)$ has a cover of total $\ell_1$ diameter at most $\lfloor w/2\rfloor$.
\end{lemma}
\begin{proof}
We first lift one connected component at a time. For an edge with tail $z$ and direction $i$, mark the four incident plaquette centers in doubled coordinates,
\begin{equation}
 2z+e_i\pm e_j,\qquad j\ne i.
\end{equation}
Join supported edges whose marks agree modulo $2\la$. A plaquette meets supported edges of at most one component, so the field of each component is flat. A mark set has diameter two. For a component of $w_*$ edges, align its mark sets along a spanning tree as in Lemma~\ref{lem:clean}, now using translations in $2\la$. Their total diameter is at most $2w_*<2d$. Every shared mark consequently agrees in the lift.

Choose the resulting $w_*$ lifted edges and give them value one, with zero elsewhere on the grid. On any plaquette touching a chosen edge, all supported incidences of the projected plaquette line up by their common mark. Hence this finite field is flat. A grid potential for it is constant outside a sufficiently large box, whose exterior is connected. Subtract the constant to obtain a finitely supported potential $f$. Sum $f$ modulo two over each fiber of $q$. Taking a gradient commutes with this finite sum since unit translation bijects adjacent fibers. Each supported edge has exactly one chosen lift. Thus the component, and then $X$, is a gradient on $V$.

It remains to bound the diameter of the lifted face corners. Fix two such corners $u,v$ and a coordinate $i$, interchanging them if $u_i>v_i$. For each integer $u_i\le t<v_i$, some face crosses from level $t$ to level $t+1$. Indeed, coincident plaquette marks make the corresponding dual squares meet along an edge, and the common half-diagonal translation preserves this incidence. A crossing square is normal to an axis other than $i$ and its source edge lies in the plane $z_i=t$.

The restriction of $f$ to this plane is therefore nonzero and finitely supported. In each of the two in-plane directions its support has a minimum and maximum coordinate. The edges just outside these extrema give at least four distinct nonzero gradient edges in the plane (Fig.~\ref{fig:slice}). If $w_i$ counts component edges directed along $i$, disjoint slices give
\begin{equation}
 4|u_i-v_i|\le w_*-w_i,
 \label{eq:slices}
\end{equation}
where $w_*$ is the component size. Summing over the three axes counts every edge twice. Thus $2\|u-v\|_1\le w_*$. The corners form a single patch of the required diameter, unchanged by translation by $\tau_{st}$. Sum over components.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.53cm,y=.53cm, font=\footnotesize,>=Stealth]
\draw[guide!70,step=.53cm,line width=.32pt] (0,0) grid (7,5);
\foreach \x/\y in {2/1,3/1,2/2,3/2,4/2,5/2,3/3,4/3,5/3,4/4}
  \fill[deepteal] (\x,\y) circle (2pt);
\foreach \x/\y/\u/\v in {2/2/1/2,5/3/6/3,4/4/4/5,3/1/3/0}
  \draw[ochre,line width=1.35pt] (\x,\y)--(\u,\v);
\foreach \x/\y in {1/2,6/3,4/5,3/0}
  \draw[ochre,fill=white,line width=.75pt] (\x,\y) circle (1.8pt);
\node[anchor=west] at (8.2,4.45) {$z_i=t$};
\fill[deepteal] (8.53,3.25) circle(2pt);
\node[anchor=west] at (9.12,3.25) {$f=1$};
\draw[ochre,line width=1.35pt] (8.15,2.08)--(8.92,2.08);
\node[anchor=west] at (9.12,2.08) {$\partial f=1$};
\node[anchor=west,inner sep=1pt] at (8.22,.83) {$\ge 4$ edges per slice};
\end{tikzpicture}
\caption{The slice estimate. A single nonzero transverse edge forces a finite, nonempty set of vertices with $f=1$ in the plane. Four boundary edges are highlighted. The set can have holes or several components.}
\label{fig:slice}
\end{figure}

\section{Recovery below the two distances}\label{sec:lower}
Here we prove the positive statements of Theorem~\ref{thm:main}. Write $J=F\cup G$ and let $T$ be the set of first-layer locations in $F\cap G$. We will use the bound
\begin{equation}
 |J|+|T|\le |F|+|G|.
 \label{eq:pay}
\end{equation}
Assume $|J|<d$. Each block of $\Delta$ is supported on at most $|J|$ qubits since each gate has one leg there. In view of \eqref{eq:K} we need only consider flat $\Delta$. Lemma~\ref{lem:face} makes it a gradient.

\subsection{The cancellation at a clean late gate}
Fix a target block $t$. Include all direct target legs of $J$ and both sets $H_{st}(\Delta_s)$ for $s\ne t$. Call the latter union $H$. To see what else is needed, work at a gate of the second matching. If this gate belongs to $J$, all its inputs are already included, block by block. Otherwise let $a,a'$ be the local restrictions of $a_F,a_G$. The local difference is $a+a'$, since no late flip occurs here. Write $z$ for the three local input bits, $h$ also for the local check shift, and
\[
 \delta_a \mu(z)=\mu(z+a)+\mu(z).
\]
The gate's contribution to \eqref{eq:cross} is
\begin{align}
 &\delta_a \mu(z+a+a'+h)+\delta_{a'}\mu(z)\notag\\
 &\qquad=\delta_{a+a'}\mu(z)+\delta_h\delta_a \mu(z+a+a').
 \label{eq:cancel}
\end{align}
The identity follows by cancellation of the two values at $z+a'$. The first term on the right can depend on $z_t$ only if some \emph{other} source bit differs. The target edge is then in $H$ by the partner property of \eqref{eq:face}. In particular this accounts for the entire phase when $h=0$.

For a nonzero check shift the second difference in \eqref{eq:cancel} is affine. For $\{s,u,t\}=\{A,B,C\}$ its coefficient of $z_t$ is
\begin{equation}
 a_s h_u+a_u h_s .
 \label{eq:coef}
\end{equation}
A nonzero $a_s$ is already accounted for if the source differs. Otherwise $a_s=a'_s=1$. The unique early gate owning that source qubit must belong to $T$. For an early gate $g$ denote by $I_{st}(g)$ the target leg of the late gate reached along its source leg $s$. Only these additional edges, for $g\in T$, need be considered.

\subsection{Counting the direct edges}
Let $A_t\subseteq J$ consist of locations whose leg on at least one source $s\ne t$ has $\Delta_s=1$. Then
\begin{equation}
 |\supp\Delta_s|\le |A_t| \qquad(s\ne t),
\end{equation}
because every changed edge has an owner in $J$. By Lemma~\ref{lem:face}, $H$ has total $\ell_1$ cover cost at most
\begin{equation}
 \sum_{s\ne t}\big\lfloor|\supp\Delta_s|/2\big\rfloor
 \ \le\ |A_t|.
 \label{eq:half}
\end{equation}
Every direct target leg of $A_t$ already belongs to $H$. For an early gate $g\in A_t$, follow the changed source edge to the late layer. Its partner $I_{st}(g)$ also lies in $H$.

If $h=0$, add a unit patch for each remaining direct leg. The total cost is at most $|J|$. Lemma~\ref{lem:clean} and \eqref{eq:translate} prove the scalar test. Taking one history to be the identity gives detection for $r<d$. Taking both histories of size at most $r$ gives recovery for $2r<d$, with or without plaquette measurement.

If $h$ is supported on one block, \eqref{eq:coef} leaves at most one possible additional target edge per shared early gate for each fixed $t$. If $t$ itself is the measured block, there is no such edge. The cost is at most $|J|+|T|$ in $\ell_1$. By \eqref{eq:pay} this proves the one-block guarantee.

\subsection{A shared gate with two extra edges}
For arbitrary $h$ both terms in \eqref{eq:coef} can occur. The two extra edges have a special position. If $(w,i)$ is the direct edge on the target, lift $w$ to the grid. Using \eqref{eq:legs}, the two late targets are
\begin{equation}
 (w,i+1),\qquad(w+e_i-e_{i+2},i+2),
 \label{eq:partners}
\end{equation}
via source blocks $t+1$ and $t+2$, respectively. These and the direct edge make the path
\begin{equation}
 w+e_i-e_{i+2}\ \to\ w+e_i\ \to\ w\ \to\ w+e_{i+1}.
 \label{eq:three}
\end{equation}
Its endpoints differ by $\delta_i=(1,1,1)-2e_i$ up to sign. Its four vertices have $\rho$-diameter two, since the endpoint displacement costs two and all other pairs are at most two unit steps apart.

Use $\rho$ for the entire cover. The bound \eqref{eq:half} still holds since $\rho\le\|\cdot\|_1$. Use a unit patch for each direct leg outside $A_t$. For $g\in T\cap A_t$ at most one additional edge remains. For $g\in T\setminus A_t$ replace the unit patch for its direct leg by \eqref{eq:three}, at an additional cost of one. Thus the total is at most $|J|+|T|$ again, now in $\rho$. If $2r<b$, Lemma~\ref{lem:clean} gives \eqref{eq:moment} for every check product. This proves recovery for any linear selection of star outcomes.

To verify the metric comparisons used here, each expression in the maximum \eqref{eq:rho} is subadditive and bounded by $\|\cdot\|_1$. The three pair sums add to twice that norm. Hence
\begin{equation}
 \tfrac23\|z\|_1\le \rho(z)\le\|z\|_1 ,
 \label{eq:bound}
\end{equation}
which also gives the two stated inequalities for $b$.

\section{Faults that attain the bounds}\label{sec:upper}
\subsection{A logical winding}
A list $\ell$ of edges defines $Z_\ell$ on one block by the phase $(-1)^{\sum_{e\in\ell}x(e)}$. Repeated edges cancel in pairs. Consider a grid walk from $0$ to a nonzero period $p$. Project its edges onto the torus, storing each step as its positive edge regardless of traversal direction. The parity of this list vanishes on every gradient.

If $\|p\|_1<2d$, then $p\notin 2\la$, so a binary character $\chi:\la\to\F$ has $\chi(p)=1$. To see it as a field choose representatives $r(v)$ and set
\[
 f(z)=\chi\big(z-r(qz)\big).
\]
Translating $z$ by a period changes $f$ by a constant. Its gradient descends to a flat field on $V$ and has parity one on the walk. Thus $Z_\ell$ has opposite signs on two code orbits. In particular the walk for a shortest $\ell_1$ period proves the asserted $Z$ distance.

A $Z$ on each listed $A$ edge just after its late gate implements this logical error using at most $d$ locations. It passes projection. Splitting the list between two histories of length at most $r$ when $2r\ge d$ gives a nonscalar product in \eqref{eq:KL}. This proves the native converses. Any recovery that begins with a specified measurement is itself a possible recovery before measurement, so this obstruction holds for every readout.

\subsection{A shortest path for the readout norm}
\begin{lemma}\label{lem:word}
The minimum cost of a walk to $p$ using $\pm e_i$ at cost one and $\pm\delta_i$ at cost two equals $\rho(p)$.
\end{lemma}
\begin{proof}
The triangle inequality gives the lower bound. If a coordinate vanishes or all coordinates have a common weak sign then $\rho=\|\cdot\|_1$. Otherwise $\rho$ is the sum of the two largest absolute coordinates. Subtract the signed diagonal matching the three signs. All three absolute values decrease by one and $\rho$ decreases by two. Repeat until ordinary steps finish the walk.
\end{proof}

Choose $p\in\la$ attaining $b$. By \eqref{eq:bound}, $\|p\|_1\le 3b/2<2d$. Replace each signed diagonal of a minimum-cost walk by \eqref{eq:three} in the appropriate direction. For each such path select the first-layer gate whose $A$ leg is its middle edge. Cancel pairs of identical selections, leaving a set $S$ of gates. Write $J_0$ for the list of ordinary steps. We have
\begin{equation}
 2|S|+|J_0|\le b,\qquad |S|<d.
\end{equation}
The list $\ell$ comprising the three target edges for each member of $S$ and all of $J_0$ retains the walk parity, so $Z_\ell$ is logical. If $2r\ge b$, split $J_0$ into lists $P',Q'$ of length at most $r-|S|$ each.

\subsection{A pair of physical Pauli histories}\label{sec:twins}
The following prescription uses only products of single-qubit Paulis within each native fault.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & Early gates in $S$ & Late gates on $A$\\
\midrule
$F$ & $IXX$ & $Z$ on $P'$\\
$G$ & $ZXX$ & $Z$ on $Q'$\\
\bottomrule
\end{tabular}
\end{center}
All omitted factors are identities. Late $Z$ factors are accumulated modulo two. Both histories have the same flip $a$ entirely on $B,C$. Each has at most $r$ locations.

We construct a check shift $h=\partial f$ with $h_A=0$. Follow each flipped $B$ edge to its late gate and require $h_C=1$ on that gate's $C$ leg. Similarly, each flipped $C$ edge requires $h_B=1$ on a $B$ leg. In each block at most $|S|<d$ edges are prescribed. The all-ones field is flat, so Lemma~\ref{lem:clean} supplies potentials attaining these values. Keep only the value-one endpoint of each prescribed edge in the potential support. This preserves every prescription and uses at most $|S|$ stars per block.

At each late gate with local bits $z$, the mixed difference for this choice is
\begin{equation}
 \delta_h\delta_a \mu(z)=z_A(a_Bh_C+a_Ch_B).
 \label{eq:mixed}
\end{equation}
The two terms sum the two outer edges in \eqref{eq:three}. The early $Z$ factors supply the middle edges and the late $Z$ factors supply the ordinary steps. Hence, on the code,
\begin{equation}
 P E_F^\dagger T_h E_G P=Z_\ell P.
 \label{eq:bad}
\end{equation}
Before projection, the operator translates by $h$ and multiplies by the loop phase on $A$. Equation~\eqref{eq:bad} contradicts the check test even for the single measurement with projectors $(I\pm T_h)/2$, since the difference of its two tests is \eqref{eq:bad}. If $2r<d$, $h$ must be nontrivial by native correctability. If $2r\ge d$, the unmeasured obstruction alone suffices.

The construction targets $A$ using checks on $B,C$. Cycle the block labels $A\mapsto B\mapsto C\mapsto A$ and translate the old $C$ edges by $q(1,1,1)$ when they become $A$. Direct substitution in \eqref{eq:legs} sends the gate indexed by $(v,i)$ to the one indexed by $(v+i,k)$ in the same layer. This is a symmetry of both matchings and of the code. It gives the converse for any two measured blocks. This proves the criteria in Theorem~\ref{thm:main}. Section~\ref{sec:feedback} supplies the explicit corrections.

\subsection{How much information is lost?}
The example admits a stronger description than a failed scalar test. Each history above is unitary. For every code state, \eqref{eq:mixed} and the equality of flips give
\begin{align}
 E_G\psi&=T_h E_F Z_\ell\psi, \label{eq:identity}\\
 B_{s,\alpha}E_G\psi&=\chi_\alpha(f)\,B_{s,\alpha}E_F Z_\ell\psi .
 \label{eq:record}
\end{align}
The second equality follows since $T_h$ acts as $\chi_\alpha(f)$ in the branch. The corresponding binary version replaces that sign by the measured eigenvalue.

Choose two orthogonal normalized orbit states $u,v$ with $Z_\ell u=u$ and $Z_\ell v=-v$. Then $\psi_\pm=(u\pm v)/\sqrt2$ are orthogonal and exchanged by $Z_\ell$. Suppose a fair coin hidden from the receiver selects $F$ or $G$. For \emph{each} record, writing $B$ for its projector, the unnormalized density matrix for either input is
\begin{equation}
 \frac12\sum_{\epsilon\in\{+,-\}}
 B E_F\ket{\psi_\epsilon}\bra{\psi_\epsilon}E_F^\dagger B .
 \label{eq:erase}
\end{equation}
Thus the classical record and the residual data together have identical states for these two inputs. This argument also covers a single parity measurement. In the window $b\le 2r<d$ the same mixture is exactly reversible before readout.

\begin{corollary}[Active logical inputs]\label{cor:slots}
For either restriction in \eqref{eq:slots}, projection onto the original code is exact up to a scalar exactly for $r<d$. The correction criteria before readout and after full readout remain $2r<d$ and $2r<b$ even if the recovery need work only on the restricted inputs.
\end{corollary}
\begin{proof}
The positive statements restrict immediately. A nontrivial loop has odd pairing with a coordinate class, since those classes span the flat fields modulo gradients. In the single triple $p$, every column occurs in one block. Target that block by placing the late $Z$ faults there or by cycling the measured construction. From $A$ to $B$ and then $C$ the target edge labels are unchanged. The all-zero orbit and the orbit with just this active bit set have opposite signs under the loop. Both are permitted in either restriction, so the same tests fail.
\end{proof}

\section{An adaptive recovery at the native distance}\label{sec:feedback}
How can a circuit retain the information lost in \eqref{eq:erase}? The order of the two check types matters once a correction is inserted between them. The protocol below needs one Clifford operation between the two rounds. Its gates act within triples of the second matching.

\subsection{The decoder}
Write $U_1\ket{x}=(-1)^{P_1(x)}\ket{x}$ for the second ideal layer. For a location set $J$, let $D_t(J)$ be its direct edges in block $t$. For a flip $e$ and a reference word $u$, use the region
\begin{equation}
 \mathcal R_t(J,e;u)=D_t(J)\cup
     \bigcup_{s\ne t} H_{st}(u_s+e_s).
 \label{eq:region}
\end{equation}
The sets $H_{st}$ are the projected square perimeters defined before Lemma~\ref{lem:face}.

\begin{enumerate}
\item Measure the plaquettes, obtaining $s_Z$. In each block choose a minimum-weight flip with that record. Denote the joint choice by $u$. Ties are arbitrary.
\item Apply the Clifford
\begin{equation}
 C_u=U_1 X^u U_1^\dagger .
 \label{eq:adjust}
\end{equation}
Then measure all stars, obtaining $\alpha$.
\item Find any set $J$ of at most $r$ locations and a flip $e$ supported on its direct qubits with $\sy(e)=s_Z$. Require in addition that the linear system
\begin{align}
 z_t&\ \text{supported in }\mathcal R_t(J,e;u),\notag\\
 z\cdot\partial f&=\alpha\cdot f \quad(f\in\G)
 \label{eq:solve}
\end{align}
have a solution $z$. Apply $Z^z$ for any one such solution.
\end{enumerate}
Failure to find a solution can be declared a decoding failure. It will occur only on records of zero amplitude under the promise below. In \eqref{eq:solve} it suffices to test the individual star generators.

\begin{theorem}[Staged recovery]\label{thm:decoder}
For every $2r<d$ this decoder corrects $\E_r$. For each error and each observed pair of records, the corrected state is the ideal output times a scalar independent of the encoded input.
\end{theorem}

The crucial freedom is to use different flips in the two classical problems. The first choice $u$ need only minimize weight separately in each block. The second search allows every consistent physical flip and imposes the native location budget jointly. It does not have to recover the actual history.

\subsection{The remaining phase}
A history $F$ survives the first record only if $\sy(e_F)=s_Z$. Then $h=u+e_F$ is flat with weight at most $2r$ per block. By Lemma~\ref{lem:face}, $h$ is a gradient word. Thus a code amplitude obeys $\psi(x+h)=\psi(x)$. Applying \eqref{eq:adjust} to \eqref{eq:history} gives
\begin{align}
 (C_uE_F\psi)(x)&=W_F(x)\psi(x),\notag\\
 W_F(x)&=w_F(x+h)(-1)^{R_h(x)+L_F(x+h)},\notag\\
 L_F(y)&=P_1(y+a_F)+P_1(y+e_F).
 \label{eq:residue}
\end{align}
Only late locations where $c_F$ flips a bit contribute to $L_F$. These are faulty triples. The derivative $R_h$ can depend on a target edge only when a partner is flipped by $h$. Hence $W_F$ depends only on the regions $\mathcal R_t(F,e_F;u)$.

A binary Fourier expansion expresses this diagonal as a sum of $Z^z$ on these same regions. Indeed a coefficient with a bit outside the region changes sign when the summation variable is flipped there. Star measurement retains only the masks satisfying \eqref{eq:solve}. This proves existence of a candidate on every nonzero branch. It remains to prove that \emph{any} candidate will correct all the surviving terms.

If $r\le2$, the first record actually determines $e_F$. A nonzero flat difference of weight below $d$ has at least six edges. In the lift used in Lemma~\ref{lem:face} a nonempty finite potential has at least two boundary edges in each direction. A difference of two candidates has weight at most four. In this case $h=0$ and one may simply solve for a $Z$ error of weight at most $r$ per block. At $r=3$ and $d\ge7$ the two complementary halves of a six-edge star already have identical plaquette records. We give a bound that also handles arbitrarily many ambiguities.

\subsection{Three flips on one source block}
For a field $x$ write $|x|_S=|\supp x\cap S|$. For a set of source edges $S$, abbreviate the union of the translated perimeters by $H_{st}(S)$.

\begin{lemma}[Joint support]\label{lem:triple}
Let $x,y$ be two flips of weight at most $r$ in the same source block with the same plaquette record. Let $u$ be any minimum-weight flip for this record and put
\[
 S=\supp(u+x)\cup\supp(u+y).
\]
If $2r<d$, then $H_{st}(S)$ admits a cover of total $\ell_1$ diameter at most
\begin{equation}
 \left\lfloor\frac{|x|_S+|y|_S}{2}\right\rfloor .
 \label{eq:threebound}
\end{equation}
\end{lemma}
\begin{proof}
We first choose potentials $f,g$ for $u+x,u+y$ with a common lift on their joint support. For a flat field of weight $w<d$, the construction in Lemma~\ref{lem:face} also covers the unit cubes based at the nonzero vertices of its potential, at cost at most $w/2$. To see this, use the bounding box of the lifted face corners of each component. For any nonzero vertex $z$ of the finite potential and axis $i$, the plane at $z_i$ contains a nonzero transverse edge. Its dual face reaches both levels $z_i,z_i+1$. Thus the whole cube at $z$ lies in the box. The sum of the three side lengths is at most $w_*/2$ by \eqref{eq:slices}, applied to the two extrema separately for each axis. Summing the potentials over fibers can only remove support from the projected union.

The two coverings together cost at most $2r<d$. Align the patches as in Lemma~\ref{lem:clean}. The set
\[
 A=\{v:(f(v),g(v))\ne(0,0)\}
\]
then has representatives $p(v)$ with $p(v+i)=p(v)+e_i$ whenever both vertices belong to $A$. Indeed the outgoing edge is contained in a cube at $v$.

Take a connected component $K$ of $A$ under unit adjacency. Let $W$ consist of the edges of $S$ incident on $K$. These sets partition $S$. Every boundary edge of $K$ belongs to $W$. Such an edge exists, since a positive step out of a lifted coordinate maximum cannot stay in $K$. The restrictions of $u+x$ and $u+y$ to $W$, extended by zero, are gradients of $f$ and $g$ restricted to $K$ and set to zero elsewhere. Consequently $u$ can be changed to $x$ or $y$ on $W$ alone without changing the plaquette record. Set $c=|x|_W+|y|_W$. Minimality gives
\begin{align}
 |u|_W&\le\min(|x|_W,|y|_W),\notag\\
 |W|&\le |u|_W+c\le 3c/2 .
 \label{eq:localmin}
\end{align}
The number $c$ is even, since a gradient has even weight. Each restricted gradient has weight at most $c\le 2r<d$. At least one is nonzero, so $c\ge6$.

Let $L$ be the $\ell_1$ diameter of the lifted vertices of $K$. Choose a pair attaining it, and let $l_i$ be the absolute coordinate separations. Project $K$ onto the plane transverse to $i$. The projection is connected and contains points at distance $L-l_i$. It has at least $L-l_i+1$ distinct points. Each gives a line along $i$ with at least two boundary edges, at the extreme occupied vertices on that line. The consistency of the lifts ensures they remain distinct boundary incidences on the torus. Hence
\begin{equation}
 |W|\ge 2\sum_i (L-l_i+1)=4L+6.
 \label{eq:projection}
\end{equation}
Combining \eqref{eq:localmin} and \eqref{eq:projection} gives $L+3\le c/2$. For $c\ge12$ this follows directly, and for $c=6,8,10$ use integrality of $L$.

The unit cubes based at the lifted vertices of $K$ have joint diameter at most $L+3$. The dual face of every edge of $W$ lies on the cube of its incident vertex in $K$, whether the vertex is the head or the tail. Translating by $\tau_{st}$ and summing over components proves \eqref{eq:threebound}.
\end{proof}

\subsection{Why one candidate corrects the entire branch}
\begin{proof}[Proof of Theorem~\ref{thm:decoder}]
Compare two candidate pairs $(J,e)$ and $(J',e')$. Fix a target $t$. For each other block $s$ apply Lemma~\ref{lem:triple} to $e_s,e'_s,u_s$ and denote its disagreement set by $S_s$. Let $H$ be the union of the two resulting perimeter sets. Mark a location of $J$ if its direct target edge belongs to $H$, and let $a$ be the number marked. Define $a'$ similarly for $J'$.

For each $s\ne t$ one has $|e_s|_{S_s}\le a$. Each such flipped edge has an owner in $J$, distinct for distinct edges of that block. The owner's target leg is on the corresponding perimeter and hence is marked. Similarly $|e'_s|_{S_s}\le a'$. Each of the two perimeter sets thus costs at most $(a+a')/2$. Adding the unmarked direct edges costs at most $|J|+|J'|-a-a'$. The union of both candidate regions therefore costs at most $2r<d$.

By Lemma~\ref{lem:clean} the union is cleanable in each block. Any two solutions of \eqref{eq:solve} have difference with zero pairing against gradients. By cleaning it also has zero pairing against all flat words. The two corresponding $Z$ operators therefore cancel on the code. This applies in particular to the chosen correction and every surviving Fourier term in \eqref{eq:residue}. Summation over terms and histories proves the branch identity.
\end{proof}

At fixed $r$ the classical search is polynomial in the block size. On records satisfying the promise the first search need only test flips up to weight $r$. The last search requires at most $\sum_{j=0}^r\binom{2n}{j}8^j$ candidates and a binary linear solve for each. The quantum feedback acts separately on the late triples. On a late triple with reference bits $(a,b,c)$, the diagonal part of $C_u$ before the flip has exponent
\begin{align}
 &a\,yz+b\,xz+c\,xy\notag\\
 &\qquad{}+ab\,z+ac\,y+bc\,x+abc ,
 \label{eq:clifford}
\end{align}
where $x,y,z$ are its three data bits. Thus one uses only $X$, $Z$ and controlled-$Z$ gates up to a global sign. The classical bound can be large when the radius grows.

\subsection{A Pauli frame after full readout}\label{sec:terminal}
Suppose both rounds of measurements must be performed before any correction. In the reduced range $2r<b$, even a Pauli correction suffices. Find the same minimum representative $u$ from $s_Z$. Use the same candidate pairs $(J,e)$ but enlarge the direct support in a different way. For each late triple $g$ let $k_t(g)$ be its leg in block $t$. Use
\begin{align}
 \mathcal T_t(J,e)&=D_t(J)\cup \{k_t(g):g\in P_t(e)\},\notag\\
 P_t(e)&=\{g\text{ late}:\exists s\ne t,\ e_s(k_s(g))=1\}
 \label{eq:terminal}
\end{align}
in place of $\mathcal R_t$ in \eqref{eq:solve}. Apply $X^u$ followed by the resulting $Z^z$.

To prove this, commute $X^u$ through the star measurement. For a surviving history $F$, its effect before the star measurement is now multiplication by
\[
 w_F(x+h)(-1)^{R_{a_F}(x+h)} ,
 \qquad h=u+e_F .
\]
At a clean late gate the early flip equals $e_F$ locally. At a faulty late gate all legs are direct. This gives the support in \eqref{eq:terminal}. Any candidate flip on the direct legs can be realized by assigning each flipped bit to one of its selected owners.

For two candidates with the same record, the union of the two sets in \eqref{eq:terminal} lies in the cover constructed in Sec.~\ref{sec:lower}. Indeed, outside the direct legs a partner flip either differs between candidates or occurs in both. In the first case charge the corresponding face of the difference. In the second case the common early owner supplies the additional target edge. The total $\rho$ cost is at most $2r<b$. The Fourier and cleaning argument above therefore applies unchanged. Both protocols attain their respective bounds with explicit operations on the data.

\section{Orientation and code design}\label{sec:examples}
Changing a sign in the step generators is easy to implement at the level of the gate list. Replace $q(x,y,z)$ by $q(x,y,-z)$ and relabel a reversed edge by the positive edge at its other endpoint. This identifies the two CSS codes. The $\ell_1$ distance is unchanged, whereas the first term in \eqref{eq:rho} need not be. Table~\ref{tab:or} shows three consequences.

\begin{table}[t]
\caption{Three choices of periods, each scaled by $m\ge1$. The last two columns give the readout distance before and after reflecting the third coordinate. Counts are per block.}
\label{tab:or}
\centering
\begin{tabular}{@{}lrrrr@{}}
\toprule
Lattice & $n$ & $d$ & $b$ & $b_{\rm refl}$\\
\midrule
Diagonal & $27m^3$ & $3m$ & $2m$ & $3m$\\
Index 38 & $114m^3$ & $6m$ & $5m$ & $4m$\\
Index 70 & $210m^3$ & $7m$ & $5m$ & $6m$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The sharp loss from two stars}
Let $\lambda=(1,1,-1)$ and use the quotient
\begin{align}
 q_m(x,y,z)=\big(&x\bmod m,\ (y-x)\bmod 3m,\notag\\
                 &(z+x)\bmod 3m\big).
 \label{eq:diag}
\end{align}
Its periods are $m(a,a+3j,-a+3k)$. At unit scale, if $3\nmid a$ each absolute coordinate is at least one. Otherwise all coordinates are multiples of three. The period $\lambda$ attains $d=3$ and $b=2$. After reflection, a nonzero period of cost at most two would have all three coordinates of absolute value one and congruent modulo three. They would have the same sign, contradicting \eqref{eq:rho}. Both distances scale by $m$.

The native correction radius is $\lfloor(3m-1)/2\rfloor$ and the full-readout radius is $m-1$. Thus the universal sufficient condition $3r<d$ is sharp as a function of $d$ on this family. The bad pair has a short description. For $j=0,\ldots,m-1$ choose the early gate with $A$ edge
\begin{equation}
 (v_j,2),\qquad v_j=q_m((j+1)\lambda).
\end{equation}
Use $IXX$ on these $m$ gates in one history and $ZXX$ in the other. On each of $B,C$ multiply the stars at the $m$ vertices $(u,-1,0)$ in the quotient coordinates, $u\in\Z/m\Z$. For the prescribed legs in Sec.~\ref{sec:twins}, the two relevant edges have direction 2 and tails $v_j-q_m(e_1+e_2)$ and $v_j-q_m(e_1)$. Each has exactly one endpoint in the chosen vertex set. The resulting paths wind through $m\lambda$. For $m=1$ this is the two-star parity in the introduction. The reflected circuit at the same size corrects a single fault after full readout.

\paragraph{The two histories on numbered wires.}
At $m=1$, drop the trivial first coordinate. Number vertices $(a,b)\in\Z_3^2$ by $3a+b$. Number the wires by $3v+i$, adding $0,27,54$ for the three blocks. Both faults act on the first-layer triple $(2,46,60)$. Measuring the product of the stars at vertex 6 on $B,C$ exposes the logical loop on wires $\{0,2,22\}$ of $A$. The plaquette outcomes alone prescribe the same feedback for both histories, namely
\[
 \mathrm{CZ}_{0,80}\,\mathrm{CZ}_{22,47}
 \quad\text{followed by}\quad X_{46}X_{60}.
\]
The $IXX$ history then has trivial star record. The $ZXX$ history gives minus signs at vertices 0 and 1 of $A$, corrected by $Z_2$. Thus the feedback preserves precisely the distinction lost by the two-star measurement.

\subsection{Two larger tilted examples}
The index-38 lattice is the congruence
\begin{equation}
 x+7y+11z=0\pmod{38}
\end{equation}
used for the 114-qubit torus \cite[App.~A.2]{zou}. Its periods $(1,-1,4)$ and $(2,2,2)$ attain $b=5$ and, after reflection of the latter, $b_{\rm refl}=4$. Reflection therefore reduces the full-readout radius from two to one at $m=1$.

For index 70 use columns $(1,1,16)$, $(0,2,22)$ and $(0,0,35)$. This is the period lattice obtained from the 210-qubit example of Li, Preskill and Xu \cite[Table~III]{li}. Taking binomial exponent differences gives step generators $(1,0,2),(1,2,3),(0,3,1)$ in $\Z_2\times\Z_5\times\Z_7$. The kernel conditions reduce to $y=x\bmod 2$ and $z=5x+11y\bmod 35$. The periods $(2,2,-3)$ and $(5,1,1)$ attain the two readout minima, with reflection in the second case. At $m=1$ both orientations correct two faults after full readout. Before readout both correct three.

For a direct finite check of the lower bounds in either row, a vector with $\rho<c$ satisfies $|x|,|y|,|z|<c$. Intersect these ranges with the listed congruences and test the four inequalities in \eqref{eq:rho}. For $d$ use the same coordinate bounds and the absolute sum. The Lean proofs eliminate the integer parameters of the columns at unit scale and then use homogeneity.

\subsection{Full correction at every odd distance}
\begin{prop}[Cyclic family]\label{prop:cyclic}
For $r\ge0$ let $s=r+1$ and $N=s^3+r^3$. The map to $\Z/N\Z$ given by
\begin{equation}
 q(x,y,z)=s^2x+r^2y-rs z \pmod N \label{eq:cyclic}
\end{equation}
has $d=b=2r+1$. Thus $3(s^3+r^3)$ qubits per block suffice for $r$ native faults even with full readout.
\end{prop}
\begin{proof}
The vector $(1,1,2)$ maps to one. The columns
\[
 (s,r,0),\quad(0,s,r),\quad(r,0,s)
\]
are periods and their determinant is $N$, so they generate the kernel. The first has both lengths $2r+1$. Conversely, suppose a period $(x,y,z)$ has $\rho\le 2r$. Write its coefficients in the displayed basis as $a,b',c$. By inversion
\[
 Na=s^2x+r^2y-rs z
\]
and likewise by cyclic rotation. Since $|x|+|z|\le2r$ and $|y|\le2r$, the absolute numerator is bounded by $2r(s^2+r^2)<2N$. Thus each coefficient is in $\{-1,0,1\}$.

If exactly one is nonzero, the period has cost $s+r$. If two are nonzero, the coordinates not shared by the two columns already have absolute sum $s+r$. With three nonzero signs some cyclic neighbors have equal sign. Their common coordinate has magnitude $s+r$. All cases contradict $\rho\le2r$, except the zero vector.
\end{proof}

\section{Minimum block sizes}\label{sec:opt}
We optimize over all finite translation quotients, keeping the gate order \eqref{eq:legs} and full terminal readout. By Theorem~\ref{thm:main} the design problem is to minimize the index $N$ subject to $b\ge 2r+1$. The objective counts the data qubits $3N$ in one block. A complete three-block circuit uses $9N$ data qubits and $6N$ native gates.

\begin{prop}[Packing bound]\label{prop:packing}
Write $B_r=\{z\in\Z^3:\rho(z)\le r\}$. Every such quotient correcting $r$ faults satisfies
\begin{align}
 12N&\ge 12|B_r|=22r^3+33r^2+26r+c_r,\notag\\[-2pt]
 c_r&=\begin{cases}12,&r\text{ even},\\3,&r\text{ odd}.\end{cases}
 \label{eq:count}
\end{align}
\end{prop}
\begin{proof}
The map $q$ is injective on $B_r$, since a collision gives a nonzero period of cost at most $2r$. To count the ball first take the ordinary $\ell_1$ ball. A point with $j$ negative coordinates is specified by choosing their positions, subtracting one from their magnitudes, and assigning three nonnegative remainders of sum at most $r-j$. The count is
\[
 \sum_{j=0}^3\binom{3}{j}\binom{r+3-j}{3}
   =\tfrac13(4r^3+6r^2+8r+3).
\]
Outside this octahedron, write $\|z\|_1=r+t$, $t>0$. All three coordinates are nonzero and their signs are mixed. The pair inequalities are equivalent to all three magnitudes being at least $t$. They imply the bound on the absolute value of the signed sum for each of the six mixed signs. Subtracting $t$ from each magnitude leaves sum $r-2t$. There are therefore
\[
 6\sum_{t=1}^{\lfloor r/2\rfloor}\binom{r-2t+2}{2}
\]
extra points. Adding the two expressions gives \eqref{eq:count}, for example by taking differences two radii apart.
\end{proof}

Write $N_{\rm cyc}=(r+1)^3+r^3$. For any feasible $N$, the packing bound gives
\begin{equation}
 11N_{\rm cyc}+c_r\le 12N+7r+11.
 \label{eq:ratio}
\end{equation}
Since $N$ grows at least cubically, the ratio of the cyclic size to the minimum has limit superior at most $12/11$. The following exact results show how close one can get at small radii.

\begin{theorem}[First four radii]\label{thm:finite}
The minimum block lengths for $r=1,2,3,4$ after full readout are $21,96,258,534$, respectively. Each is attained by a cyclic quotient with $b=d=2r+1$.
\end{theorem}
\begin{table}[t]
\caption{Minimum examples. Use $q(x,y,z)=x+uy+vz\bmod N$. A shortest period is displayed in the last column. The native circuit always uses three such blocks.}
\label{tab:short}
\centering
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
$r$ & $|B_r|$ & $N$ & $n$ & $u$ & $v$ & Period\\
\midrule
1 & 7 & 7 & 21 & 4 & 2 & $(-2,0,1)$\\
2 & 31 & 32 & 96 & $-10$ & 4 & $(-4,0,1)$\\
3 & 81 & 86 & 258 & 40 & 30 & $(-4,0,3)$\\
4 & 171 & 178 & 534 & 72 & 22 & $(-4,5,0)$\\
\bottomrule
\end{tabular}
\end{table}
\begin{proof}
For the upper bounds Table~\ref{tab:short} gives surjections, since the first coefficient is one. To reproduce the finite check, set $s=2r$ and enumerate $y,z$ with $|y|+|z|\le s$. For each pair the allowed first coordinates are the integers in
\begin{align}
 [-s+M,s-M]\cap[-s-y-z,s-y-z],\notag\\
 M=\max(|y|,|z|).
 \label{eq:interval}
\end{align}
In the residue class $x=-uy-vz\bmod N$ the only solution in all four checks is the zero vector. The displayed periods give equality for both distances. Lean verifies the same exclusions by integer arithmetic on the congruence and norm inequalities.

For the converse, \eqref{eq:count} settles $r=1$. At $r=2$ it leaves only $N=31$. Every group of prime order is cyclic and the first step must be nonzero. Taking it as the generator, the $31^2$ choices of the other two steps all have a nonzero relation of cost at most four. The kernel checks these choices against a list of 85 vectors, one from each opposite pair in $B_4\setminus\{0\}$.

For $r=3,4$ we must allow noncyclic groups. The remaining indices are $81$ through $85$ and $171$ through $177$, respectively. Use a triangular basis for $\la$ with columns
\begin{equation}
 (a,0,0),\qquad (u,b_0,0),\qquad (v,w,c).
 \label{eq:hnf}
\end{equation}
Here $a,b_0,c>0$, $ab_0c=N$, $0\le u,v<a$ and $0\le w<b_0$. The elementary reduction in Appendix~\ref{app:logical} gives this form. We may take $a>s$.

For every factorization and every allowed triple of residues, the certificate finds integers $j,k$, not both zero, giving the last two coordinates
\[
 y=jb_0+kw,\qquad z=kc.
\]
It tests $x_0=(ju+kv)\bmod a$ and $x_0-a$ against \eqref{eq:interval}. Either success produces a nonzero period of cost at most $s$. If $k=0$ one can first try $1\le j\le\lfloor s/b_0\rfloor$ independently of $v,w$. Otherwise take $1\le k\le\lfloor s/c\rfloor$ and try $j$ near $-\lfloor kw/b_0\rfloor$. For $|y|\le s-kc$ it suffices to go at most $1+\lfloor(s-kc)/b_0\rfloor$ in either direction.

The outer enumeration covers every possible triangular basis. For each one a successful inner test supplies an explicit short period, so correctness requires only the soundness of a hit. The finite Boolean evaluations and the implication from each hit to a short period are checked separately in Lean.
\end{proof}

\paragraph{A 63-qubit implementation.}
For the first row, number the edges of a block by $3v+i$, with $0\le v<7$, and add offsets $0,21,42$ for $A,B,C$. The two gates using wire zero are $(0,38,46)$ and $(0,31,47)$, in that order. The complete schedule contains 42 triples. With the encoder of the supplement, the input triples $p$ and $m$ occupy wires $(1,23,42)$ and $(2,21,43)$, respectively, before encoding. Initializing these six wires in $\ket{+}$ and all other wires in $\ket0$ prepares the inputs for two CCZ states. Encoding uses Hadamard and controlled-$X$ gates. Only the 42 native locations are covered by the fault guarantee.

\section{Implications for protocols}\label{sec:discussion}
The two distances give different design constraints. A protocol that must read every stabilizer before feedback needs $b\ge 2r+1$. Selecting a lattice by $d$ alone can cost a full fault of protection even on 27-qubit blocks. If the protocol allows one intervention after measuring the plaquettes, Theorem~\ref{thm:decoder} attains the native radius with the original orientation.

One question is whether the search in \eqref{eq:solve} can be replaced by an efficient decoder at growing radius. Another is how to protect the measurements and feedback themselves. The criteria here concern ideal projective instruments. They give no failure probability under circuit-level noise. Trajectory simulations such as those in Ref.~\cite[Sec.~IV]{hirasaki} address a complementary question about performance in a specified noise model.

\appendix
\section{The determinant on a general torus}\label{app:logical}
This appendix proves Proposition~\ref{prop:logical} using only grid integration, integer reduction and finite sums. It also fixes a period basis for implementing \eqref{eq:slots} on a skew torus.

\subsection{Periods and integer carries}
For each $i=0,1,2$ choose a period $p_i$ with coordinates above $i$ zero and coordinate $i$ as small and positive as possible. Such a period exists since some positive multiple of $e_i$ is a period. Write $m_i=(p_i)_i$. Reducing a grid point successively along $p_2,p_1,p_0$ puts it in the box $\prod_i[0,m_i)$, with integer coordinates throughout. Two distinct representatives of a vertex in this box would differ at a highest coordinate by a nonzero amount smaller in magnitude than its minimum. Thus the box gives unique representatives $R(v)$. Reducing a period to zero proves that the columns form a basis. Subtracting earlier columns from later ones also reduces the entries above the diagonal as in \eqref{eq:hnf}.

Define integer carries $K_j$ by
\begin{equation}
 R(v)+e_i-R(v+i)=\sum_j K_j(v,i)p_j.
 \label{eq:carry}
\end{equation}
The two paths across a square have the same total carry, so each $K_j$ satisfies \eqref{eq:flat} over the integers. Let $X^j=K_j\bmod 2$. Integrating \eqref{eq:carry} along a grid path to $p_k$ shows that $X^j$ has period $\un_{j=k}$.

For any flat $x$, take a grid potential $f$ for its pullback. The function $f(z+p)+f(z)$ has zero gradient for $p\in\la$. It is constant in $z$ and additive in $p$. Let $\ell_j$ be its value at $p_j$. Evaluating $f$ at $R(v)+e_i$ in the two ways given by \eqref{eq:carry} yields
\[
 x=\sum_j\ell_j X^j+\partial(f\circ R).
\]
This proves the classification by periods. Every orbit has equal size, since it is a coset of the gradient subgroup. There are $2^3$ classes per block and $2^9$ jointly. Equation~\eqref{eq:P} gives their normalized uniform states as an orthonormal basis.

\subsection{The six path sum}
Let $E_i f(v)=f(v+i)$, $E_{-i}=E_i^{-1}$ and $D_i=1+E_i$. Write $X_i(v)=X(v,i)$. Flatness reads $D_iX_j=D_jX_i$. With arguments in path order $C,B,A$, both layer phases together are the trilinear form
\begin{equation}
 T(X,Y,Z)=\sum_{(i,j,k)}\sum_{v\in V}
 X_i(v)(E_iY_j)(v)(E_iE_jZ_k)(v),
 \label{eq:cup}
\end{equation}
where the outer sum runs over the six permutations. This follows by taking the first vertex of the path as the summation variable in \eqref{eq:legs}.

We detail the cancellation of gradients. Over $\F$, summation by parts gives $\sum_v (D_i f)E_i g=\sum_v fD_i g$. If $X=\partial f$, the remaining factor multiplying $f$ after this step is
\[
 (D_iY_j) E_iE_j Z_k+Y_j E_j D_i Z_k .
\]
The terms cancel in pairs under $i\leftrightarrow j$ and $i\leftrightarrow k$, respectively. If $Y=\partial f$, first shift to the vertex after the first edge. Transferring the difference onto its two neighbors gives
\[
 (E_{-i}E_{-j}D_j X_i) Z_k+(E_{-i}X_i)D_j Z_k .
\]
Now exchange $i,j$ in the first term and $j,k$ in the second. Reversing paths by $X_i(v)\mapsto X_i(-v-i)$, and similarly for the other fields, reduces the last slot to the first. Thus $T$ depends only on the three classes whenever the fields are flat.

\subsection{Distinct and repeated cuts}
From the reduction order, $X^j(v,i)=0$ if $j>i$. Also
\begin{equation}
 X^i(v,i)=\un_{R(v)_i=m_i-1}.
\end{equation}
For three distinct cuts a nonzero path in \eqref{eq:cup} must match each direction to its cut index. Indeed both triples are permutations and each index must be at most its matched direction. For the unique matching order we need three shifted top-digit conditions. For any fixed $\alpha_i\in V$, the map
\[
 v\longmapsto \big(R(v+\alpha_i)_i\big)_{i=0}^2
\]
is a bijection onto the box. Addition in coordinate $i$ is translation modulo $m_i$ once the original higher digits are known. Starting at $i=2$ therefore reconstructs every digit uniquely. Exactly one vertex meets the three conditions. The value of $T$ is one.

For repeated cuts it is important that we have integer lifts. Write $X=K\bmod 2$ for such a lift and $H_i=\binom{K_i}{2}\bmod 2$, with $\binom{a}{2}=a(a-1)/2$ also for negative integers. The two-step sums of $K$ agree on a square. Applying the binomial identity for their common sum gives
\begin{equation}
 X_i E_i X_j+X_j E_j X_i=D_iH_j+D_jH_i .
 \label{eq:square}
\end{equation}
Pair the first two directions of $T(X,X,Z)$ using \eqref{eq:square}. Summation by parts leaves the sum of $H_j E_jD_iZ_k$ over all permutations and vertices. It vanishes by flatness of $Z$ under $i\leftrightarrow k$. Reversal treats an equal final pair. Expanding $T(X+Y,X+Y,X)=0$ for two integrally lifted cuts leaves $T(X,Y,X)=0$ as well.

Consequently precisely the six monomials on distinct indices survive. Over $\F$ their sum is the determinant of the period matrix. Reversing the row order from path order to block order does not change it. This proves Proposition~\ref{prop:logical}.

\section{Checking the proofs}\label{app:lean}
The \href{https://github.com/boweiliu0428/open-problem-solutions/tree/main/native-ccz/lean}{Lean proofs} and \href{https://github.com/boweiliu0428/open-problem-solutions/tree/main/native-ccz/circuits}{circuits and decoders} accompany the \href{https://boweiliu0428.github.io/papers/native-ccz.html}{online manuscript}. The proofs use Lean~4 and Mathlib at version 4.36.0. Its ambient data are a finite abelian group $V$ and a surjection $\Z^3\to V$. With the pinned dependencies installed, run the two commands
\begin{flushleft}
\lean{lake build NativeCCZ}\\
\lean{lake env lean NativeCCZ/Checks/Audit.lean}
\end{flushleft}
The audit checks all declarations and allows only the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. The finite exclusions use \lean{decide +kernel}. For a second check, invoke
\begin{flushleft}
\lean{lake env lean -s 65536 --run}\\[-2pt]
\hspace*{1em}\lean{NativeCCZ/Checks/Replay.lean}
\end{flushleft}
as one command. Lean replays all declarations and transitive dependencies from an empty kernel environment and checks each resulting type.

\begingroup
\raggedright\small
\paragraph{Proof guide.}
All names below are relative to \lean{NativeCCZ}. The combined gate and distance statement is \lean{cubic\_ccz}. For a complete run on the active input slots see \lean{Construction.adaptive\_ccz} or \lean{Construction.measured\_ccz}. The instance with one fault on 63 data qubits is \lean{Construction.example21}.\par
\smallskip
\textit{Encoding.} \lean{BoxChart.logical\_action} and \lean{BoxChart.encoding\_inner} give the logical phase and common normalization. The namespace \lean{Extraction} contains \lean{one\_ccz}, \lean{two\_ccz} and the restricted criteria \lean{detect\_iff}, \lean{before\_iff} and \lean{after\_iff}.\par
\smallskip
\textit{Faults and readout.} See \lean{circuit\_eq}, \lean{physical\_span}, \lean{accepted\_iff}, \lean{recovery\_iff}, \lean{selected\_equiv}, \lean{block\_rule} and \lean{readout\_iff}. The geometry enters through \lean{small\_closed}, \lean{z\_distance} and \lean{rho\_is\_word\_length}. Theorems \lean{pauli\_ambiguity} and \lean{Confusable.erases} give the branch identities and the equality of mixtures, using unnormalized orthogonal vectors of equal nonzero norm.\par
\smallskip
\textit{Staged decoder.} In \lean{Feedback}, \lean{triple\_cover} proves Lemma~\ref{lem:triple} and \lean{pair\_region} combines the two source blocks. Theorems \lean{staged\_decoder} and \lean{staged\_circuit} prove the corrected branch identity for the error span and the explicit faulty circuit. The Pauli correction after full readout is \lean{terminal\_decoder}. The identity for the Clifford gates is \lean{Construction.clifford\_gates}.\par
\smallskip
\textit{Block sizes.} See \lean{Cyclic.family}, \lean{Count.points\_count}, \lean{measured\_packing}, \lean{size\_comparison} and \lean{minimum\_one} through \lean{minimum\_four}, together with \lean{ShortCodes} for the matching examples.\par
\endgroup

The formal statements use unitary recovery as in \eqref{eq:unitary} and exact finite sums. The channel interpretation, the asymptotic division in \eqref{eq:ratio}, the runtime estimate and the supplementary Python implementation are outside the formalization.

\section{Building the circuits}\label{app:lists}
The ten JSON and CSV pairs cover Table~\ref{tab:short} and both orientations in Table~\ref{tab:or} at $m=1$. Each CSV gives the layer, location and three global wire numbers. The JSON also specifies the encoder, checks and logical operators. Vertices are ordered lexicographically in the quotient coordinates stored in the file. The edge $(v,i)$ has local wire number $3v+i$ using the vertex index for $v$. All indices start at zero.

\paragraph{Encoder.}
In one block form the $n\times(N+2)$ binary matrix with columns
\[
 X^0,\ X^1,\ X^2,\ \partial\un_1,\ldots,\partial\un_{N-1}.
\]
Here $\un_j$ is the indicator of vertex $j$. The last $N-1$ columns are independent because only constant functions have zero gradient. The period pairing makes the first three independent modulo the others. Reduce the matrix to an identity above zero rows by binary row additions, using three additions for a row swap. Reversing the sequence gives a controlled-$X$ circuit.

Start with the three logical qubits on local wires $0,1,2$ and zeros elsewhere. Apply Hadamards on wires $3$ through $N+1$ and execute the reversed sequence. Each logical basis vector becomes a normalized superposition over exactly one gradient orbit. Apply this encoder independently to all blocks and run the two matchings. After successful correction, undo the encoder to recover the logical outputs on the input wires.

\paragraph{Searching for a correction.}
Match pairs of partial syndromes to enumerate the bounded flips. For each joint flip, choose a gate for each bit still uncovered. Draw the allowed edges of \eqref{eq:region} or \eqref{eq:terminal} in each block, keeping isolated vertices. A $Z$ solution exists exactly when every component has an even number of minus stars. Necessity follows by summing degrees modulo two. For sufficiency pair the minus stars and connect each pair by a path.

An odd component forces an extra fault on some edge crossing its boundary. Branch over such edges and their two possible owners, enlarging the region one gate at a time. Each gate adds at most one edge per block. With $k$ locations left, more than $2k$ odd components in a block rule out a solution.

\paragraph{Checks on the files.}
Run \lean{python verify.py} in the circuit supplement. The program compares all 3,222 triples with \eqref{eq:legs}, replays the controlled-$X$ operations, and substitutes the resulting linear forms into every physical cubic monomial. Cancellation modulo two must leave just the six determinant terms, with no vertex variables.

For the 21-qubit code and both 27-qubit orientations, we check all 9,450 single-location nonidentity Paulis up to phase. Each Fourier term is tested with staged recovery and, when $b>2$, with the final Pauli frame. The file \lean{witness\_27.json} gives the two histories of Sec.~\ref{sec:examples} and their records. Additional tests include ambiguous half-stars at radii three and four. These computations test the implementation separately from the formal proofs.

\section*{AI-use statement}
OpenAI Codex assisted with the mathematical development, including the readout norm, the adaptive recovery and the size bounds. It wrote and checked the Lean formalization, generated the example circuits, drafted the manuscript and checked the cited literature against the source texts.


\newpage
\begin{thebibliography}{10}
\raggedright
\setlength{\itemsep}{3pt}
\bibitem{cups}
N.~P. Breuckmann, M.~Davydova, J.~N. Eberhardt, and N.~Tantivasadakarn,
``Cups and Gates I: Cohomology Invariants and Logical Quantum Operations,''
\href{https://doi.org/10.1007/s00220-026-05570-z}{Commun. Math. Phys. \textbf{407}, 86 (2026)}.

\bibitem{jacob}
A.~Jacob, C.~McLauchlan, and D.~E. Browne,
``Single-Shot Decoding and Fault-tolerant Gates with Trivariate Tricycle Codes,''
\href{https://arxiv.org/abs/2508.08191v3}{arXiv:2508.08191v3} (2026).

\bibitem{magic}
V.~Menon, J.~P. Bonilla Ataides, R.~Mehta, A.~Gu, D.~B. Tan, and M.~D. Lukin,
``Magic Tricycles: Efficient Magic-State Generation with Finite Block-Length Quantum LDPC Codes,''
\href{https://doi.org/10.1103/ghhp-cytl}{Phys. Rev. X \textbf{16}, 021014 (2026)}.

\bibitem{zou}
X.~Zou,
``Tilting the Three-Dimensional Toric Code for Distance-Optimal Lattices and Their Memory Costs,''
\href{https://arxiv.org/abs/2611.37781v1}{arXiv:2611.37781v1} (2026).

\bibitem{scruby}
T.~R. Scruby, M.~Vasmer, and D.~E. Browne,
``Non-Pauli errors in the three-dimensional surface code,''
\href{https://doi.org/10.1103/PhysRevResearch.4.043052}{Phys. Rev. Research \textbf{4}, 043052 (2022)}.

\bibitem{condition}
J.~C. Magdalena de la Fuente and T.~R. Scruby,
``Efficiently estimating failure rates of fault-tolerant logical non-Clifford blocks,''
\href{https://arxiv.org/abs/2609.19485v1}{arXiv:2609.19485v1} (2026).

\bibitem{kl}
E.~Knill and R.~Laflamme,
``Theory of quantum error-correcting codes,''
\href{https://doi.org/10.1103/PhysRevA.55.900}{Phys. Rev. A \textbf{55}, 900 (1997)}.

\bibitem{branchkl}
K.~Bharti, T.~Haug, and A.~Tanggara,
``Syndrome measurements enable deterministic fault-tolerant $T$ gates,''
\href{https://arxiv.org/abs/2609.29890v1}{arXiv:2609.29890v1} (2026).

\bibitem{menon}
V.~Menon, R.~Mehta, A.~Gu, A.~C. Diaconu, D.~B. Tan, X.~Xiao, M.~J. Gullans, Q.~Xu, H.~Zhou, M.~D. Lukin, and J.~P. Bonilla Ataides,
``Single-shot magic state factories for quantum LDPC codes,''
\href{https://arxiv.org/abs/2610.10731v1}{arXiv:2610.10731v1} (2026).

\bibitem{li}
C.~Li, J.~Preskill, and Q.~Xu,
``Transversal dimension jump for product qLDPC codes,''
\href{https://arxiv.org/abs/2510.07269v2}{arXiv:2510.07269v2} (2026).

\bibitem{hirasaki}
Y.~Hirasaki and J.~Y. Lee,
``Logical CCZ state cultivation,''
\href{https://arxiv.org/abs/2610.20591v2}{arXiv:2610.20591v2} (2026).
\end{thebibliography}
\end{document}